\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Partial results on the Window Conjecture of Chee and Etzion},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{thm}[lemma]{Theorem}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\wt}{wt}

\title{Partial results on the Window Conjecture\\ of Chee and Etzion}
\author{Vamshi Jandhyala}
\date{3 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Let $q$ be a prime power and let $O$ be an $r$-subset of $\Z_m$. Chee and Etzion conjectured that there is always a
map $w:\Z_m\to\F_q^r$ under which every translate $x+O$ is sent to a basis; equivalently, some $[m,r]_q$ code has
every translate of $O$ as an information set. They proved this when $r\le q$ or $m-r\le q$. When $O$ is an interval
the statement was proved earlier by Hollmann and Tolhuizen. We prove it when $r=q+1$, and hence whenever
$\min(r,m-r)\le q+1$. We give two product constructions: a lifting from $\Z_n$ to $\Z_{pn}$ for $p\le q$, which with
the previous result settles every $O$ when $m=sn$ with the prime factors of $s$ at most $q$ and $n\le 2q+3$, and a
restriction of scalars from $\F_{q^{p-1}}$ to $\F_q$, which gives binary examples of unbounded rank at odd lengths.
An arc labelling, combined with a discrete Kronecker lemma of Bollob\'as, Janson and Riordan, shows that, for fixed $r$,
at most $O_r(m^{r-1})$ of the $\binom mr$ offset sets can fail, and that a counterexample must satisfy a short linear
relation among its differences. For $q\ge3$ a random assignment
argument shows that all but an exponentially small proportion of offset sets of size $r$ work, uniformly in $m$,
as $\min(r,m-r)\to\infty$. Exhaustive searches find no counterexample for $q=2$, $r\le 7$ and small $m$; every binary offset set of length at
most $16$ works. The
lifting and restriction of scalars constructions, and the covering lemma behind the case $r=q+1$, are formalised
in Lean.
\end{abstract}


\section{Introduction}

Throughout, $q$ is a prime power, $m\ge1$, and $O=\{o_1,\dots,o_r\}$ is a set of $r$ distinct elements of $\Z_m$.
For $x\in\Z_m$ the \emph{window} $E_x=x+O$ is the translate of $O$ by $x$; windows are indexed by $x$, so two windows
with different indices count as different even if they are equal as sets. We say that a map $w:\Z_m\to\F_q^r$
\emph{works for $O$} (over $\F_q$) if for every $x$ the vectors $w(x+o_1),\dots,w(x+o_r)$ form a basis of $\F_q^r$,
and that $O$ \emph{works over $\F_q$} if some such $w$ exists.

Chee and Etzion~\cite{CE26} built efficient Baranyai partitions of the $k$-subsets of $\Z_m\times\F_k$ for
$k\in\{3,4,5,7\}$ from such maps. Their Window Lemma~\cite[Lemma~2.11]{CE26} proves by a greedy argument that $O$
works whenever $r\le q$, and their construction for larger $k$ needs more. In the Conclusion they state:

\begin{quote}
\textbf{Window Conjecture} \cite[Conjecture~7.1]{CE26}. \emph{Let $q$ be a prime power, let $r\le m$ be positive
integers, and let $o_1,\dots,o_r$ be distinct elements of $\Z_m$. Then there is a map $w:\Z_m\to\F_q^r$ such that,
for every $x\in\Z_m$, the vectors $w(x+o_1),\dots,w(x+o_r)$ form a basis of $\F_q^r$.}
\end{quote}

Reading the columns of an $r\times m$ matrix as the values $w(0),\dots,w(m-1)$, the conjecture asks for a linear
$[m,r]_q$ code in which every cyclic translate of $O$ is an information set. Chee and Etzion note this and deduce
from the duality between information sets of a code and of its dual that $O$ works if and only if its complement
$\Z_m\setminus O$ works; so the Window Lemma also covers $m-r\le q$, and the open range is $q<r<m-q$
\cite[Section~7]{CE26}.

For example, over $\mathbb F_2$ the set $O=\{0,1,3\}\subseteq\Z_7$ has $r=3=q+1$, one beyond the Window Lemma.
Writing vectors of $\mathbb F_2^3$ as three-bit binary numbers, the values $w(0),\dots,w(6)=1,2,4,5,7,3,6$ work: each
of the seven windows $\{x,x+1,x+3\}$ carries a basis (Section~\ref{sec:q1}, Case~4). Figure~\ref{fig:arcs} shows a
map for $O=\{0,4,7\}\subseteq\Z_{12}$ that works over every field.

\emph{What was known.} Two special cases are classical. If $O=\{0,1,\dots,r-1\}$ is an interval, the conjecture asks
for a code in which every $r$ cyclically consecutive positions form an information set. A cyclic $[m,r]_q$ code has
this property, but exists only when $z^m-1$ has a factor of degree $r$ over $\F_q$, as Chee and Etzion
remark~\cite[Section~7]{CE26}. The interval case was settled in full by Hollmann and Tolhuizen~\cite{HT08}. Answering a
question of Martinian and Trott~\cite{MT07} on codes correcting a single wrap-around burst of erasures, they proved
that for every field and all $n\ge k$ there is a $k\times n$ matrix in which every $k$ cyclically consecutive columns
are independent. This is exactly the Window Conjecture for intervals, for every $m$ and every field. Chee and Etzion do
not cite~\cite{HT08} or~\cite{MT07}. By the affine invariance of Lemma~\ref{lem:affine} below, every arithmetic
progression with a difference prime to $m$ follows as well. (An induction using complement duality and concatenation
of words gives another short proof of the interval case; we do not claim it and do not present it.) The second
classical case is that of maximum distance separable codes: if $m\le q+1$, a doubly extended Reed--Solomon code has
every $r$-set of positions as an information set~\cite[Chapter~11]{MS77}. This case is already contained in
$r\le q$ or $m-r\le q$.

\emph{Our results.} We prove the conjecture one step beyond the greedy range, and we give constructions that reach
sets of every size.

\begin{theorem}[Section~\ref{sec:q1}]\label{thm:A}
Every $O\subseteq\Z_m$ with $|O|=q+1$ works over $\F_q$. Consequently $O$ works over $\F_q$ whenever
$\min(|O|,m-|O|)\le q+1$.
\end{theorem}

For $m=pn$ write $\pi:\Z_m\to\Z_n$ for reduction modulo $n$; the \emph{fibres} of $O$ are its intersections with the
cosets of $n\Z_m$, and $c(a)=|O\cap\pi^{-1}(a)|$ is the size of the fibre over $a\in\Z_n$.

\begin{theorem}[Section~\ref{sec:lift}]\label{thm:B}
Let $m=pn$ with $2\le p\le q$, and put $S_k=\{a\in\Z_n:c(a)>k\}$ for $0\le k<p$. If every nonempty $S_k$ works over
$\F_q$ (as a subset of $\Z_n$), then $O$ works over $\F_q$. In particular every $O\subseteq\Z_m$ works over $\F_q$
whenever $m=sn$ with every prime factor of $s$ at most $q$ and $n\le 2q+3$; for $q=2$ this covers all
$m\in\{2^a,3\cdot2^a,5\cdot2^a,7\cdot2^a\}$.
\end{theorem}

\begin{theorem}[Section~\ref{sec:scalars}]\label{thm:C}
Let $m=pn$ with $p\ge2$, and suppose that every nonempty fibre of $O$ has exactly $p-1$ elements. Let
$S=\pi(O)\subseteq\Z_n$. If $S$ works over $\F_{q^{p-1}}$, then $O$ works over $\F_q$. In particular this holds
whenever $|S|\le q^{p-1}$. For example, over $\F_2$, for every odd $p\ge3$ and every odd $n>2^{p-1}$, every $O\subseteq
\Z_{pn}$ with $2^{p-1}$ nonempty fibres of $p-1$ points each works; these sets have rank $(p-1)2^{p-1}$ and odd length.
\end{theorem}

\begin{theorem}[Section~\ref{sec:arcs}]\label{thm:D}
Let $r\ge2$. There is $B=B(r)$ such that if $O$ fails to work over some field, then
$\sum_{i=1}^{r-1}h_i(o_{i+1}-o_1)\equiv0\pmod m$ for some nonzero $h\in\Z^{r-1}$ with $\max_i|h_i|\le B$. Hence at
most $O_r(m^{r-1})$ of the $r$-subsets of $\Z_m$ fail to work over some field.
\end{theorem}

For the last result let $T_j$ be the largest size of an intersection of $j$ windows with distinct indices.

\begin{theorem}[Section~\ref{sec:random}]\label{thm:E}
Let $q\ge3$, $h\ge2$ and $\delta>0$. There is $r_0(h,\delta)$ such that every $O$ with $|O|=r\ge r_0$ and
$T_2+T_h\le(1-\delta)r$ works over $\F_q$, for every $m$. Consequently there are absolute constants $c>0$ and $r_1$ such
that a uniformly random $r$-subset of $\Z_m$ works over every $\F_q$ with $q\ge 3$ with probability at least
$1-e^{-c\min(r,m-r)}$ whenever $\min(r,m-r)\ge r_1$.
\end{theorem}

Theorem~\ref{thm:D} is worded for an ordering $(o_1,\dots,o_r)$ of $O$; the conclusion holds for every ordering.
Theorem~\ref{thm:E} is asymptotic: in the two examples we scanned, the smallest powers of two at which our explicit
sufficient conditions hold are $r=2^{53}$ and $r=2^{75}$; smaller ranks that are not powers of two may already pass
(Remark~\ref{rem:explicit}).

\emph{Prior work.} The problem is a case of a setting studied by Gonen, Haviv, Langberg and Sprintson~\cite{GHLS20}:
codes that must recover the message from each of a prescribed family of coordinate sets, here the translates of $O$.
Their bound by the strong chromatic number of the family~\cite[Theorem~1]{GHLS20} is the mechanism of our arc
labelling (Lemma~\ref{lem:arcs}), which supplies a strong colouring with $r+1$ colours. In the converse direction,
Kumar, Rosnes and Graell i Amat~\cite[Section~IV]{KRG17} choose, for a given code, an erasure pattern all of whose cyclic
shifts are correctable. The literature on burst-erasure and streaming codes that cites~\cite{HT08} treats bursts, or
all erasure patterns of bounded weight in a sliding window. Several ingredients are known and are credited where used:
the covering lemma (Lemma~\ref{lem:cover}) is a case of Aliabadi's theorem~\cite[Theorem~2.3, Corollary~2.4]{Ali26}
and is dual to the Bose--Burton theorem~\cite{BB66}; the lifting of Section~\ref{sec:lift} is a Vandermonde
matrix-product construction~\cite{BN01} and the restriction of scalars of Section~\ref{sec:scalars} is a concatenation
with a single-parity-check inner code~\cite{For66}, our contribution being the conditions under which they carry
translates to bases; the short-relation alternative behind Theorem~\ref{thm:D} is a discrete Kronecker lemma of
Bollob\'as, Janson and Riordan~\cite[Lemma~7.7]{BJR11}, of which we give a self-contained version with an explicit
constant; and the count in Lemma~\ref{lem:last} is a MacWilliams-type identity. Our search (3 January 2027) covered
arXiv, the works citing~\cite{CE26} and~\cite{HT08}, Chee's and Etzion's recent preprints, MathOverflow and
Mathematics Stack Exchange, OEIS, Zenodo and public code repositories; it found no earlier statement of
Theorems~\ref{thm:A}--\ref{thm:E}.

\emph{What remains open.} The conjecture itself, in the range $q+1<r<m-q-1$. Over $\F_2$, combining
Theorems~\ref{thm:A} and~\ref{thm:B} with the searches of Section~\ref{sec:comp} and complement duality, every offset set
of every length $m\le16$ works; the smallest length at which this is not known is $m=17$, for $4\le r\le13$. The binary case of Theorem~\ref{thm:E} is also open; Remark~\ref{rem:binary} explains where the
argument fails. Section~\ref{sec:comp} reports exhaustive searches that found no counterexample.

\section{Preliminaries}\label{sec:prelim}

Write $V=\F_q^r$. A \emph{partial assignment} gives vectors $w(u)\in V$ to some positions $u\in\Z_m$; it is
\emph{valid} if in every window the assigned vectors are linearly independent. If $u$ is unassigned in a valid
partial assignment, each window $E$ containing $u$ \emph{forbids} at $u$ the span $F_E(u)$ of the vectors assigned on
$E\setminus\{u\}$, a proper subspace of $V$; a vector $z$ may be assigned at $u$, keeping validity, exactly when
$z\notin F_E(u)$ for all $r$ windows $E\ni u$ (indexed by $x=u-o$, $o\in O$). A valid assignment of every position
works for $O$, since each window then carries $r$ independent vectors of $V$.

\begin{lemma}[complement duality {\cite[Section~7]{CE26}}]\label{lem:dual}
$O$ works over $\F_q$ if and only if $\Z_m\setminus O$ works over $\F_q$.
\end{lemma}

\begin{proof}
For $0<r<m$, let $w$ work for $O$ and let $C\subseteq\F_q^m$ be the row space of the $r\times m$ matrix $M$ with columns
$w(0),\dots,w(m-1)$; $M$ has rank $r$. For $S\subseteq\Z_m$ with $|S|=r$, the columns on $S$ are independent if and only if
restriction $C\to\F_q^S$ is surjective, that is, if and only if no nonzero vector of $C^\perp$ is supported inside $S$.
Since $\dim C^\perp=m-r$, this says that restriction $C^\perp\to\F_q^{\Z_m\setminus S}$ is injective, hence bijective,
that is, the columns of a generator matrix of $C^\perp$ on $\Z_m\setminus S$ are independent. Apply this to
$S=x+O$ for every $x$, noting $\Z_m\setminus(x+O)=x+(\Z_m\setminus O)$. The cases $r\in\{0,m\}$ are trivial ($w(x)=e_x$
works for $O=\Z_m$).
\end{proof}

\begin{lemma}[affine invariance]\label{lem:affine}
If $O$ works over $\F_q$, so does $uO+c$ for every unit $u$ of $\Z_m$ and every $c\in\Z_m$.
\end{lemma}

\begin{proof}
If $w$ works for $O$, then $w'(y)=w(u^{-1}(y-c))$ works for $uO+c$: the window $x+uO+c$ is sent to the image under $w$
of the window $u^{-1}x+O$.
\end{proof}

\begin{lemma}[subgroup reduction]\label{lem:subgroup}
Suppose $0\in O$ and let $A=\langle O\rangle\le\Z_m$, a cyclic group of order $m'$. If $O$ works as a subset of
$A\cong\Z_{m'}$, then $O$ works as a subset of $\Z_m$.
\end{lemma}

\begin{proof}
Fix a transversal $R$ of $A$ in $\Z_m$ and, given $w_A$ working on $A$, put $w(t+a)=w_A(a)$ for $t\in R$, $a\in A$.
The window $t+a+O$ lies in the coset $t+A$ and is sent to $w_A(a+O)$, a basis.
\end{proof}

\begin{lemma}[{\cite[Lemma~2.11]{CE26}}]\label{lem:greedy}
At most $q$ proper subspaces of $V$ do not cover $V$. Hence, if $r\le q$, every valid partial assignment extends to a
map that works for $O$, filling the positions in any order.
\end{lemma}

\begin{proof}
Each proper subspace has at most $q^{r-1}-1$ nonzero vectors, and $q(q^{r-1}-1)<q^r-1$. At an unassigned position
the $r\le q$ forbidden subspaces therefore leave a vector free.
\end{proof}

The case $r=q+1$ rests on the structure of the covers one size larger. This is the fact formalised as
\texttt{pencil\_subspaces} (Section~\ref{sec:lean}).

The next lemma is the equality case of Aliabadi's bound on unions of $m\le q+1$ proper subspaces~\cite[Theorem~2.3 and
Corollary~2.4]{Ali26}, proved there by the same count; for hyperplanes it is dual to the Bose--Burton theorem~\cite{BB66}.
We include the short proof, which is also the one formalised.

\begin{lemma}[covering lemma]\label{lem:cover}
Let $\dim V=r\ge2$ and let $W_1,\dots,W_{q+1}$ be proper subspaces of $V$ whose union is $V$. Then the $W_i$ are
pairwise distinct hyperplanes, and there is a subspace $K$ of dimension $r-2$ with $W_i\cap W_j=K$ for all $i\ne j$.
\end{lemma}

\begin{proof}
Choose hyperplanes $H_i\supseteq W_i$; they also cover $V$. There are $q^r-q^{r-1}$ vectors outside $H_1$. A hyperplane
$H_j\ne H_1$ contains $q^{r-1}-q^{r-2}$ of them, and $H_j=H_1$ contains none, so the $q$ hyperplanes $H_2,\dots,H_{q+1}$
cover at most $q(q^{r-1}-q^{r-2})=q^r-q^{r-1}$. Equality is needed, so each $H_j$ differs from $H_1$ and the sets
$H_j\setminus H_1$ are pairwise disjoint. Since the index $1$ played no special role, the $H_i$ are pairwise distinct
and $H_j\cap H_k\subseteq H_i$ for all distinct $i,j,k$. Hence $H_j\cap H_k\subseteq H_i\cap H_j$; both have dimension
$r-2$, so they are equal, and all pairwise intersections equal one subspace $K$ (here $q+1\ge3$). A vector outside $K$
lies in exactly one $H_i$; it lies in some $W_j\subseteq H_j$, so $j=i$. Thus $H_i\setminus K\subseteq W_i$, and since
$H_i\setminus K$ spans $H_i$ (if $k\in K$ and $u\in H_i\setminus K$ then $k=(k+u)-u$), $W_i=H_i$.
\end{proof}

We also need a connectivity bound. It is the abelian Cayley case of Watkins' theorem that a connected vertex-transitive
graph of degree $\Delta$ has vertex connectivity at least $2(\Delta+1)/3$~\cite{Wat70}; we include the short proof.

\begin{lemma}[{cf.~\cite{Wat70}}]\label{lem:watkins}
Let $G$ be a finite abelian group and $D\subseteq G$ a generating set with $0\in D=-D$. If $X\subseteq G$ is nonempty and
$X+D\ne G$, then $|X+D|-|X|\ge\frac23|D|$. Consequently, deleting fewer than $\frac23|D|$ vertices from the Cayley graph
of $G$ with connection set $D\setminus\{0\}$ leaves it connected.
\end{lemma}

\begin{proof}
If no such $X$ exists there is nothing to prove. Let $k$ be the least value of $|X+D|-|X|$ over nonempty $X$ with
$X+D\ne G$, and let $X$ be such a minimiser of least size. Put $Y=G\setminus(X+D)\ne\varnothing$. As $D=-D$, $Y+D$ is
disjoint from $X$, so $|Y+D|\le|G|-|X|=|Y|+k$; hence $Y$ is also a minimiser and $|Y|\ge|X|$. After a translation
$0\in X$. Let $g\in X$, so $X'=X+g$ meets $X$, and put $I=X\cap X'$, $U=X\cup X'$. We have $|I+D|\ge|I|+k$ (if $I+D=G$
this holds because $|G|>|X+D|=|X|+k$). Since $I+D\subseteq(X+D)\cap(X'+D)$,
\[
|U+D|\le|X+D|+|X'+D|-|I+D|\le 2(|X|+k)-|I|-k=|U|+k.
\]
Also $|U+D|\le 2|X|+k-1<|X|+k+|Y|=|G|$, so minimality of $k$ forces equality throughout; thus $|I+D|=|I|+k<|G|$ and
$I$ is a minimiser, so $|I|\ge|X|$ and $X+g=X$. Hence $X$ is closed under addition, so it is a subgroup. The image
$\bar D$ of $D$ in $G/X$ is symmetric, contains $0$, generates $G/X$ and is not all of $G/X$ (as $X+D\ne G$). It has
$h\ge3$ elements: $h=1$ would make $G/X$ trivial, and $h=2$ would give $\bar D=\{0,c\}$ with $c=-c$, generating
$\{0,c\}=\bar D$. So $k=(h-1)|X|\ge\frac23h|X|\ge\frac23|D|$. For the consequence, if deleting a set $Z$ disconnects the
graph, let $X$ be a component of what remains: then $X+D\subseteq X\cup Z$ and $X+D\ne G$, so $|Z|\ge|X+D|-|X|$.
\end{proof}

\section{One more than the field size}\label{sec:q1}

In this section $r=q+1\ge3$. We prove Theorem~\ref{thm:A}; its second sentence then follows from
Lemmas~\ref{lem:greedy} and~\ref{lem:dual}. By Lemmas~\ref{lem:affine} and~\ref{lem:subgroup} we may assume $0\in O$ and
$\langle O\rangle=\Z_m$. Let $\Gamma$ be the graph on $\Z_m$ in which $u\ne u'$ are adjacent when they lie in a common
window, that is, when $u-u'\in D=O-O$. It is the Cayley graph of $\Z_m$ with connection set $D\setminus\{0\}$, and it
is connected. For $d\ne0$ let
\[
t(d)=|\{(a,b)\in O\times O:a-b=d\}|,
\]
the number of windows containing both $v$ and $v+d$, for any $v$. We fix the position $v=0$, which is filled last.

\begin{lemma}[greedy towards $v$]\label{lem:towards}
Let $P$ be a valid partial assignment leaving $v$ unassigned, and suppose that the set $U$ of unassigned positions
induces a connected subgraph of $\Gamma$. Then $P$ extends to a valid assignment of every position except $v$.
\end{lemma}

\begin{proof}
Fill $U\setminus\{v\}$ in decreasing order of distance to $v$ in $\Gamma[U]$. When $u$ is filled it has a neighbour
$u'\in U$ nearer to $v$, still unassigned. A window $E$ containing $u$ and $u'$ has at most $r-2$ assigned vectors
besides $u$, so $F_E(u)$ is not a hyperplane. By Lemma~\ref{lem:cover} the $r=q+1$ forbidden subspaces at $u$ do not
cover $V$, and $u$ can be filled.
\end{proof}

After Lemma~\ref{lem:towards} every window through $v$ is complete apart from $v$, so each forbids a hyperplane at
$v$. By Lemma~\ref{lem:cover}, $v$ can be filled unless these $r$ hyperplanes are pairwise distinct and meet pairwise in
one subspace $K$ of dimension $r-2$. We call this situation \emph{blocked}. It suffices to avoid it.

\begin{proposition}\label{prop:q1}
Theorem~\ref{thm:A} holds.
\end{proposition}

\begin{proof}
We treat four cases.

\emph{Case 1: $t(d)=r$ for some $d\ne0$.} Then $O+d=O$, so for each index $x$ of a window through $v$, the index $x-d$
gives the same set, also through $v$. Two of the forbidden hyperplanes at $v$ coincide, so $v$ is not blocked after
Lemma~\ref{lem:towards} (applied with $P$ empty).

\emph{Case 2: $q\ge3$ and $2\le t(d)<r$ for some $d$.} Fill all positions except $v$ by Lemma~\ref{lem:towards} and
suppose $v$ is blocked, with hyperplanes $H_E$ for the windows $E\ni v$, meeting pairwise in $K$. Put $u=v+d$. It lies
in $t(d)\ge2$ windows through $v$ (call them \emph{shared}), so $w(u)\in K$. Erase $w(u)$. For a shared window $E$ let
$A_E$ be the span of the vectors on $E\setminus\{u,v\}$, a subspace of $H_E$ of dimension $r-2$. As $w(u)\in K$ and
$w(u)\notin A_E$, we have $A_E\ne K$, so $A_E$ and $K$ are distinct hyperplanes of $H_E$. Put
$S_E=H_E\setminus(K\cup A_E)$. Then
\[
|S_E|=q^{r-1}-2q^{r-2}+q^{r-3}=q^{r-3}(q-1)^2>q^{r-2}
\]
because $q\ge3$, so $S_E$ is contained in no hyperplane of $H_E$ and spans $H_E$. Assigning any $z\in S_E$ at $v$ (with
$u$ empty) keeps validity: $z\notin A_E$; for another window $E'\ni v$ we have $z\in H_E\setminus K$ and
$H_E\cap H_{E'}=K$, so $z$ avoids $H_{E'}$, which contains the span on $E'\setminus\{u,v\}$ or on $E'\setminus\{v\}$.
Since $t(d)<r$, some window $F$ through $u$ misses $v$; its other $r-1$ vectors span a hyperplane $B$. The shared
hyperplanes are pairwise distinct and there are at least two, so some shared $E$ has $H_E\ne B$; as $S_E$ spans $H_E$
we may choose $z\in S_E\setminus B$, and we assign it at $v$. If $u$ were now blocked, the forbidden hyperplanes at $u$
would meet pairwise in one subspace $K'$. Two of them come from shared windows and both contain $z$, so $z\in K'
\subseteq B$, a contradiction. So $u$ can be filled.

\emph{Case 3: $q=2$ (so $r=3$) and $t(d)=2$ for some $d$.} Suppose first that two elements of $O$ differ by an element
of order two, so $m=2n$ and $O$ contains $a$ and $a+n$. The third element is not congruent to $a$ modulo $n$, so
$\pi(O)=\{\bar a,\bar c\}$ has two elements, and by Lemma~\ref{lem:greedy} there is $f:\Z_n\to\F_2^2$ under which every
translate of $\pi(O)$ is a basis. Put $w(j+bn)=(f(j),b)\in\F_2^3$ for $0\le j<n$, $b\in\{0,1\}$. In a window the two
vectors over the doubled residue differ by $e_3$, and the projections to the first two coordinates of the doubled and
single residues form a basis, so each window is a basis. (This is the case $p=2$ of Theorem~\ref{thm:B}.) Otherwise no
difference in $O$ has order two. Let $(a,b)\ne(a',b')$ be pairs in $O$ with $a-b=a'-b'=d$. Then $a\ne a'$ and $b\ne
b'$, and $a=b'$, $b=a'$ together would give $2d=0$; so exactly one of $a=b'$, $b=a'$ holds and $O$ is an arithmetic
progression $\{c-d,c,c+d\}$ with $2d\ne0$. Fill all but $v$ by Lemma~\ref{lem:towards}. The windows through $v$ are
$\{v,v+d,v+2d\}$, $\{v-d,v,v+d\}$ and $\{v-2d,v-d,v\}$; each of $v\pm d$ lies in two of them. If $v$ were blocked, both
$w(v+d)$ and $w(v-d)$ would lie in $K$, which has dimension one over $\F_2$, so they would be equal, contradicting
independence in the window $\{v-d,v,v+d\}$.

\emph{Case 4: $t(d)\le1$ for all $d\ne0$.} Then $|D|=1+r(r-1)$ and two windows with distinct indices meet in at most
one position (two common positions would repeat their difference). We preassign the positions other than $v$ of two
windows $E_1,E_2$ through $v$ so that both span one hyperplane; then $v$ cannot be blocked. Let $A=E_1\setminus\{v\}$
and $B=E_2\setminus\{v\}$, disjoint sets of size $r-1=q$. Any window other than $E_1,E_2$ contains at most one
position of $A$ and at most one of $B$, so the preassignment is valid provided the vectors on $A$ are independent, those
on $B$ are independent, and no vector on $A$ is a multiple of a vector on $B$ at a position sharing a window with it.

If $q\ge3$, let $H$ be spanned by $e_1,\dots,e_q$ in $\F_q^{q+1}$, put $e_1,\dots,e_q$ on $A$ and $e_i+\one$ on $B$, where
$\one=e_1+\dots+e_q$. With $J$ the all-ones $q\times q$ matrix, $J^2=qJ=0$, so $I+J$ is invertible and the vectors on
$B$ form a basis of $H$. Each $e_i+\one$ has at least $q-1\ge2$ nonzero coordinates, so it is not a multiple of any
$e_j$.

If $q=2$ and $v$ has two non-adjacent neighbours $y,y'$, they lie in distinct windows $E_1\ni y$, $E_2\ni y'$ through
$v$. Let $h_1,h_2,h_3$ be the nonzero vectors of a plane $H\subseteq\F_2^3$; put $h_1$ on $y$ and on $y'$, $h_2$ on the
other point of $A$ and $h_3$ on the other point of $B$. The only pair on $A\times B$ with equal vectors is $(y,y')$,
which shares no window.

In both subcases $2(r-1)$ positions are preassigned. Since $2(r-1)<\frac23(1+r(r-1))$, which is $(r-2)^2>0$,
Lemma~\ref{lem:watkins} shows that the unassigned positions induce a connected subgraph, and Lemma~\ref{lem:towards}
fills all of them except $v$. As $E_1$ and $E_2$ forbid the same hyperplane at $v$, $v$ is not blocked.

It remains to treat $q=2$ when the neighbours of $v$ are pairwise adjacent. By vertex-transitivity every closed
neighbourhood in $\Gamma$ is a clique, so the connected graph $\Gamma$ is complete (a path $a,b,c$ with $a,c$ not adjacent
would put two non-adjacent vertices in the neighbourhood of $b$). Its degree is $r(r-1)=6$, so $m=7$. Every nonzero
element of $\Z_7$ is a unit, so by Lemma~\ref{lem:affine} we may take $O=\{0,1,t\}$; distinct differences exclude
$t\in\{2,4,6\}$, and $x\mapsto1-x$ exchanges $\{0,1,3\}$ and $\{0,1,5\}$. For $O=\{0,1,3\}$ the values
$w(0),\dots,w(6)=1,2,4,5,7,3,6$, written as three-bit binary vectors, work: one checks the seven windows directly
(the map $w(x)\mapsto w(x+1)$ is the invertible linear map with $1\mapsto2$, $2\mapsto4$, $4\mapsto5$, and the window
$\{0,1,3\}$ carries $001,010,101$).

In every case $w$ is completed, which proves Theorem~\ref{thm:A}.
\end{proof}

\begin{remark}
The repair in Case~2 uses that a blocked configuration is a minimum cover. With $q+2$ windows a cover of $V$ can
contain a redundant subspace, and the argument does not extend to $r=q+2$.
\end{remark}

\section{Lifting along a quotient}\label{sec:lift}

We prove Theorem~\ref{thm:B} in a slightly more general form, whose independence statement is the one formalised
(Section~\ref{sec:lean}). The map $w$ below is a matrix-product construction with a Vandermonde matrix in the sense of
Blackmore and Norton~\cite{BN01}; what is new is the criterion, in terms of the sets $S_k$, under which it carries every
translate to a basis. Let $\pi:G\to H$ be a homomorphism of abelian groups and $\tau:G\to\{0,\dots,p-1\}$ a map that
is injective on each fibre of $\pi$. For a finite $O\subseteq G$ let $c(s)=|O\cap\pi^{-1}(s)|$, so $c(s)\le p$, and
$S_k=\{s\in\pi(O):c(s)>k\}$. Then $\sum_{k<p}|S_k|=\sum_sc(s)=|O|$.

\begin{thm}\label{thm:lift}
Let $K$ be a field, $\alpha_0,\dots,\alpha_{p-1}\in K$ distinct, and $f_k:H\to V_k$ maps into $K$-vector spaces such
that for every $y\in H$ the vectors $f_k(y+s)$, $s\in S_k$, are linearly independent. Put
\[
w(g)=\bigl(\alpha_{\tau(g)}^k\,f_k(\pi(g))\bigr)_{0\le k<p}\in\textstyle\bigoplus_kV_k .
\]
Then for every $x\in G$ the vectors $w(x+o)$, $o\in O$, are linearly independent.
\end{thm}

\begin{proof}
Let $\sum_{g\in x+O}\lambda_gw(g)=0$. Over $a\in H$ the window $x+O$ has $c(a-\pi(x))$ points, with distinct values of
$\tau$. Put $M_k(a)=\sum_{g\in x+O,\ \pi(g)=a}\lambda_g\alpha_{\tau(g)}^k$, so block $k$ of the relation reads
$\sum_aM_k(a)f_k(a)=0$. We show by induction on $k$ that $\lambda_g=0$ whenever $g$ lies over a residue of
multiplicity at most $k+1$ in $x+O$. Suppose this holds for $k-1$. In block $k$, only residues of multiplicity above
$k$ contribute; they form $\pi(x)+S_k$, on which $f_k$ is independent, so $M_k(a)=0$ for all of them. A residue $a$ of
multiplicity exactly $k+1$ lies in $\pi(x)+S_j$ for all $j\le k$, so $M_0(a)=\dots=M_k(a)=0$: the $k+1$ coefficients over
$a$ have vanishing moments of orders $0,\dots,k$ against distinct $\alpha$'s, and the Vandermonde determinant shows that
they vanish. As multiplicities are at most $p$, all $\lambda_g=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Take $G=\Z_{pn}$, $H=\Z_n$, $\pi$ the reduction, $\tau(j+bn)=b$ for $0\le j<n$, $0\le b<p$, and distinct
$\alpha_b\in\F_q$ (possible as $p\le q$). If $f_k$ works for $S_k$ with $V_k=\F_q^{|S_k|}$ (omitting empty $S_k$), then
$w$ maps each window to $|O|$ independent vectors of a space of dimension $\sum_k|S_k|=|O|$, a basis. For the second
sentence, induct on the number of prime factors of $s$: every subset of $\Z_n$ with $n\le2q+3$ works, by
Theorem~\ref{thm:A}, since $\min(r',n-r')\le\lfloor n/2\rfloor\le q+1$; and if every subset of $\Z_{n'}$ works and $p\le q$ is
prime, every subset of $\Z_{pn'}$ works by the first sentence. For $q=2$ the base lengths are $n\le7$.
\end{proof}

\section{Restriction of scalars}\label{sec:scalars}

This construction can use $p>q$. It is a concatenation in Forney's sense~\cite{For66}, with outer code over $L$ and the
$[h+1,h]$ single-parity-check code $c_0,\dots,c_h$ over $K$ as inner code; what is new is that fibres of exactly $h$
points make it carry translates to bases. Again we state the general form; its independence statement is the one
formalised.

\begin{thm}\label{thm:scalars}
Let $\pi:G\to H$, $\tau:G\to\{0,\dots,p-1\}$ be as in Section~\ref{sec:lift}, $h=p-1$, and $L\supseteq K$ fields with
$[L:K]=h$. Let $c_0,\dots,c_{h-1}$ be a $K$-basis of $L$ and $c_h=c_0+\dots+c_{h-1}$. Let $O\subseteq G$ be finite with
every nonempty fibre of size $h$, and $S=\pi(O)$. Let $f:H\to L^{|S|}$ be such that the vectors $f(y+s)$, $s\in S$, are
$L$-independent for every $y$. Then $w(g)=c_{\tau(g)}f(\pi(g))$ is $K$-independent on every translate $x+O$, and
$|O|=h|S|=\dim_KL^{|S|}$.
\end{thm}

\begin{proof}
Any $h$ of $c_0,\dots,c_h$ form a $K$-basis of $L$: omitting $c_i$ with $i<h$, the set still spans $c_i=c_h-\sum_{j\ne
i,h}c_j$. Let $\sum_{g\in x+O}\lambda_gc_{\tau(g)}f(\pi(g))=0$ with $\lambda_g\in K$. Grouping by residue gives
$\sum_{a\in\pi(x)+S}\beta_af(a)=0$ with $\beta_a=\sum_{\pi(g)=a}\lambda_gc_{\tau(g)}\in L$, so every $\beta_a=0$. The
fibre over $a$ has $h$ points with distinct $\tau$, so the corresponding $c$'s are a $K$-basis and its $\lambda_g$
vanish. The count $|O|=h|S|$ is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Apply Theorem~\ref{thm:scalars} with $G=\Z_{pn}$, $H=\Z_n$, $\tau(j+tn)=t$, $K=\F_q$, $L=\F_{q^{p-1}}$. If
$|S|\le q^{p-1}=|L|$, Lemma~\ref{lem:greedy} over $L$ supplies $f$. For the example take $q=2$, $p$ odd, $|S|=2^{p-1}$ and
$n>2^{p-1}$ odd: then $m=pn$ is odd and $r=(p-1)2^{p-1}$. Since $n\ge2^{p-1}+1$ we have $m-r\ge p(2^{p-1}+1)-(p-1)2^{p-1}=2^{p-1}+p>3$, and $r>3$,
so these sets lie in the open range $q+1<r<m-q-1$.
\end{proof}

Over $\F_2$ with $p=3$ this gives: any four fibres with two points each, at any odd $n\ge5$, a set of rank $8$ at the
odd length $3n$. Lengths divisible by $3$ and odd are not reached by Theorem~\ref{thm:B} over $\F_2$, and the arc
labelling of Section~\ref{sec:arcs} cannot certify such a set at $m=21$: it would need $8$ integer gaps of at least
$\lceil21/9\rceil=3$ summing to $21$, and for the complement $13$ gaps of at least $2$.

\begin{corollary}[full fibres]\label{cor:full}
In the setting of Theorem~\ref{thm:C}, suppose instead that every fibre of $O$ has $0$, $p-1$ or $p$ points. Let
$S=\pi(O)$ and let $F\subseteq S$ be the set of residues with full fibres. If $S$ works over $\F_{q^{p-1}}$ and $F$ works
over $\F_q$ (or is empty), then $O$ works over $\F_q$.
\end{corollary}

\begin{proof}
With $f$ for $S$ and $g:\Z_n\to\F_q^{|F|}$ for $F$, put $w(j+tn)=\bigl(c_tf(j),\,[t=h]\,g(j)\bigr)$. In a relation on a
window, the first block gives $\beta_a=0$ for every occupied residue, as before. On a fibre with $h$ points this kills
the coefficients. On a full fibre it gives $\sum_{t=0}^{h}\lambda_tc_t=0$, whose solutions are the multiples of
$(-1,\dots,-1,1)$, so $\lambda_t=-\mu_a$ for $t<h$ and $\lambda_h=\mu_a$. The second block then reads
$\sum_{a\in\pi(x)+F}\mu_ag(a)=0$, so every $\mu_a=0$. The dimension is $h|S|+|F|=|O|$.
\end{proof}

\begin{remark}
With $p=3$ over $\F_2$ and $L=\F_4$, Theorem~\ref{thm:E} applies to the outer set $S$. So for a uniformly random
$b$-subset $S\subseteq\Z_n$ with $\min(b,n-b)$ large, with probability $1-e^{-\Omega(\min(b,n-b))}$ every $O\subseteq
\Z_{3n}$ with $\pi(O)=S$ and two points in each fibre works over $\F_2$, whatever points are omitted.
\end{remark}

\section{Arc labelling and exceptional sets}\label{sec:arcs}

Write $\|y\|$ for the distance from $y\in\mathbb R$ to the nearest integer, and regard $tx/m$ modulo $1$ as a point of
the circle $\mathbb R/\Z$ for $t,x\in\Z_m$.

\begin{lemma}[arc labelling]\label{lem:arcs}
Let $K$ be any field. If for some $t\in\Z_m$ the $r$ points $to_j/m$ modulo $1$ have all cyclic gaps at least
$1/(r+1)$, then $O$ works over $K$.
\end{lemma}

\begin{proof}
Cut the circle into the half-open arcs $I_i=[i/(r+1),(i+1)/(r+1))$, $0\le i\le r$, label $I_i$ by $e_i$ for $i\ge1$ and
$I_0$ by $e_1+\dots+e_r$, and let $w(x)$ be the label of the arc containing $tx/m$ (Figure~\ref{fig:arcs}). The points $t(x+o_j)/m$ are a
rotation of the points $to_j/m$, so they are at mutual distance at least $1/(r+1)$ and lie in distinct arcs. Any $r$ of
the $r+1$ labels form a basis.
\end{proof}

In the language of~\cite{GHLS20}, the arcs give a strong colouring of the windows with $r+1$ colours, and the labels
are the columns of an $[r+1,r]$ code in which any $r$ columns are independent; this is the construction behind
\cite[Theorem~1]{GHLS20}, and the point is that $r+1$ colours need no field larger than $K$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
\def\R{1.9}
\foreach \i/\shade/\lab in {0/black!6/{e_1+e_2+e_3},1/black!18/{e_1},2/black!6/{e_2},3/black!18/{e_3}}{
  \fill[\shade] (0,0) -- (90-90*\i:\R+0.35) arc[start angle=90-90*\i, end angle=-90*\i, radius=\R+0.35] -- cycle;
  \node at (45-90*\i:\R+0.85) {$\lab$};
}
\fill[white] (0,0) circle (\R-0.35);
\draw (0,0) circle (\R);
\foreach \i in {0,1,2,3} \draw[thick] (90-90*\i:\R-0.35) -- (90-90*\i:\R+0.35);
\foreach \x in {0,...,11} {
  \draw (90-30*\x:\R-0.08) -- (90-30*\x:\R+0.08);
  \node[font=\small] at (90-30*\x:\R-0.6) {$\x$};
}
\foreach \x in {0,4,7} \fill (90-30*\x:\R) circle (3.2pt);
\foreach \x in {2,6,9} \draw[line width=1.1pt,fill=white] (90-30*\x:\R) circle (3.2pt);
\end{tikzpicture}
\caption{Lemma~\ref{lem:arcs} for $m=12$, $O=\{0,4,7\}$, $r=3$ and $t=1$. The circle is cut into four quarter arcs
labelled $e_1+e_2+e_3$, $e_1$, $e_2$, $e_3$ (each arc contains its counterclockwise end, so $3,6,9$ start new arcs), and $w(x)$ is the label of
the arc containing $x/12$. The window
$\{0,4,7\}$ (filled) has cyclic gaps of $4$, $3$ and $5$ twelfths, each at least a quarter, so its points lie in
three different arcs and carry three of the four labels, which form a basis of $K^3$. Every other window, such as
$\{2,6,9\}$ (rings), is a rotation of it, so the same holds.}
\label{fig:arcs}
\end{figure}

Bollob\'as, Janson and Riordan~\cite[Lemma~7.7 and Appendix~A]{BJR11} proved that for $m'$ elements $\bar x_i$ of $\Z_n$
and targets $b_i$, either a vanishing combination with coefficients bounded by $C(m',\delta)$ exists, or some $z$ prime
to $n$ brings every $z\bar x_i$ within $\delta n$ of $b_i$. Applied to the differences $o_{i+1}-o_1$ with targets
$b_i=\lceil im/r\rceil$ and $\delta=1/(4r(r+1))$, for $m>4r(r+1)$ (so that the rounding error $1/m$ is below $\delta$;
smaller $m$ are absorbed into $B(r)$), it gives the first sentence of Theorem~\ref{thm:D}. We give a short
self-contained proof with an explicit bound.

\begin{thm}\label{thm:short}
Let $r\ge2$, $d=r-1$, $L=2r(r+1)$, let $k\ge1$ satisfy $4^k>d(k(L-1)+1)$, and put $B=k(L-1)$. Put
$\delta_i=o_{i+1}-o_1$. If there is no nonzero $h\in\Z^d$ with $\max|h_i|\le B$ and $\sum_ih_i\delta_i\equiv0\pmod m$,
then the hypothesis of Lemma~\ref{lem:arcs} holds for some $t$, so $O$ works over every field.
\end{thm}

\begin{proof}
Let $y_i(t)=t\delta_i/m-i/r$ modulo $1$. For a trigonometric polynomial $\phi(y)=\sum_ha_he(h\cdot y)$ on
$(\mathbb R/\Z)^d$, with $e(u)=e^{2\pi iu}$ and $h$ ranging over $[-B,B]^d$, the average of $\phi(y(t))$ over $t\in\Z_m$
is $a_0=\int\phi$: for $h\ne0$ the average of $e(h\cdot y(t))$ is a unimodular constant times
$m^{-1}\sum_te(t\sum_ih_i\delta_i/m)=0$. Let
\[
P(y)=\Bigl|\frac1L\sum_{j=0}^{L-1}e(jy)\Bigr|^{2k},\qquad I=\int_0^1P(y)\,dy .
\]
$P\ge0$ has degree at most $B$, and $I\ge1/(B+1)$: $I$ is the sum of the squares of the $B+1$ nonnegative coefficients
of $(L^{-1}\sum_{j<L}z^j)^k$, which sum to $1$. If $\|y\|\ge1/L$ then $|\sum_{j<L}e(jy)|\le1/|\sin\pi y|\le1/(2\|y\|)\le
L/2$, so $P(y)\le4^{-k}$. Suppose that every $t$ has some $i$ with $\|y_i(t)\|\ge1/L$. Then, pointwise,
$\prod_iP(y_i(t))\le4^{-k}\sum_i\prod_{j\ne i}P(y_j(t))$, and averaging over $t$ gives $I^d\le d4^{-k}I^{d-1}$, so
$1/(B+1)\le I\le d4^{-k}$, contrary to the choice of $k$. Hence some $t$ has $\|y_i(t)\|<1/L$ for all $i$. After rotation
by $-to_1/m$ the points $to_j/m$ lie within $1/L<1/(2r)$ of the distinct points $i/r$, in the same cyclic order, so
their gaps exceed $1/r-2/L=1/(r+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
The first sentence is Theorem~\ref{thm:short}, applied to any ordering of $O$. For the count, fix nonzero $h$ with
$\max|h_i|\le B$ and $i$ with $h_i\ne0$. Once $o_1$ and the $o_{j+1}$ for $j\ne i$ are fixed, the congruence has at most
$\gcd(m,h_i)\le B$ solutions for $o_{i+1}$. So at most $((2B+1)^d-1)Bm^{r-1}$ ordered $r$-tuples satisfy a short relation,
and a set fails only if all its orderings do. This is $O_r(m^{r-1})$, a proportion $O_r(1/m)$ of the $\binom mr$ sets.
\end{proof}

The bound is far from the truth for small $r$. The success rate of the gap criterion of Lemma~\ref{lem:arcs} among the
$r$-sets containing $0$ is $4\,650/4\,950$ for $r=3$, $m=101$, and $225\,900/551\,300$ for $r=4$, $m=151$, but only
$4\,950/487\,635$ for $r=5$, $m=61$. Failure of the criterion is inconclusive.

\section{Random offset sets over fields of size at least three}\label{sec:random}

Throughout this section $q\ge3$ and $V=\F_q^r$. Recall that $T_j$ is the largest size of an intersection of $j$
windows with distinct indices; $T_2=\max_{d\ne0}t(d)$.

\begin{lemma}[last column]\label{lem:last}
Let $n_1,\dots,n_r$ be nonzero linear forms on $V$, let $U=\{c\in\F_q^r:\sum_ic_in_i=0\}$ and $s=\dim U$. If every nonzero
$c\in U$ has weight at least $d$ and $2s<d$, some $z\in V$ has $n_i(z)\ne0$ for all $i$.
\end{lemma}

\begin{proof}
Let $\chi$ be a nontrivial additive character of $\F_q$, so $1_{y\ne0}=q^{-1}(q-1-\sum_{b\ne0}\chi(by))$. Multiply these
identities for $y=n_i(z)$, expand, and sum over $z\in V$; as $\sum_z\chi(\psi(z))=0$ for a nonzero linear form $\psi$,
the number of $z$ with all $n_i(z)\ne0$ is (an identity of MacWilliams type, cf.~\cite[Chapter~5]{MS77}, derived here
directly)
\[
N=\sum_{c\in U}(-1)^{\wt(c)}(q-1)^{r-\wt(c)}\ \ge\ (q-1)^r-(q^s-1)(q-1)^{r-d}.
\]
Since $q\le(q-1)^2$ for $q\ge3$ and $2s<d$, we have $q^s\le(q-1)^{2s}\le(q-1)^d$, so $N>0$.
\end{proof}

We use the symmetric local lemma~\cite{EL75}, \cite[Chapter~5]{AS08} in its variable form: if each of finitely many
events is determined by a set of independent random variables, has probability at most $p$, and shares variables with at
most $D$ other events, and $ep(D+1)\le1$, then with positive probability none occurs.

\begin{thm}\label{thm:random}
Let $h\ge2$ and put $\ell=\lceil\log_2r\rceil$, $L=120\ell$, $a=L+10\ell$, $g=r-T_2-T_h$ and
$d=\lceil(r+1-T_2)/(a+1)\rceil$. Suppose $r\ge1024$, $L\le r$, $g>0$, $2\le h\le d$ and
\begin{equation}\label{eq:cond}
4\Bigl(ar+\frac{adT_h}{g}\cdot\frac{\binom rh}{\binom dh}\Bigr)<d^2 .
\end{equation}
Then $O$ works over $\F_q$.
\end{thm}

\begin{proof}
\emph{Step 1: marks.} Mark each position independently with probability $60\ell/r\le1$. The number $X$ of marks in a
window has mean $\mu=60\ell$, and $\mathbb Eb^X\le e^{\mu(b-1)}$ for $b=2,\frac12$ gives $\Pr(X>2\mu)\le(e/4)^\mu$ and
$\Pr(X<\mu/2)\le(2/e)^{\mu/2}$, both at most $e^{-\mu/8}$. A window event depends on $r$ marks and shares marks with fewer
than $r^2$ others, and $2e^{-7.5\ell}\le2r^{-10}$ is small enough, so by the local lemma there is a marking $P$ with
between $30\ell$ and $L$ marks in every window. Fix it.

\emph{Step 2: random columns.} Give the unmarked positions independent uniform vectors of $V$. A window has at most
$r-30\ell$ assigned columns, and they are dependent with probability at most $\sum_{i<r-30\ell}q^{i-r}\le q^{-30\ell}$.
Fix a marked position $v$ and let $I$ be the set of the $r$ indices of windows through $v$. For $u\in\Z_m$ let
$B_u=\{i\in I:u\in E_i\}$; for $u\ne v$, $|B_u|=t(u-v)\le T_2$. An \emph{allowed family} at $v$ is a choice, for each
$i\in I$, of a nonzero linear form $n_i$ vanishing on the assigned columns at unmarked positions of $E_i$. For $A\subseteq
I$ let $s(A)$ be the dimension of the space of linear relations among $(n_i)_{i\in A}$. We claim that with positive
probability, jointly with independence in every window, for every marked $v$, every allowed family and every nonempty
$A\subseteq I$, with $k=|A|$,
\begin{equation}\label{eq:three}
s(A)\bigl(r-k+s(A)\bigr)\le ak+\sum_{u\notin P}s(A\cap B_u).
\end{equation}
Fix $v$, $A$ and a $k$-tuple of nonzero forms of rank $k-s$. The right side of~\eqref{eq:three} is determined by the
tuple. The tuple is allowed exactly when, at each unmarked $u$, the column $w(u)$ lies in the common kernel of the forms
indexed by $A\cap B_u$, an event of probability $q^{-(|A\cap B_u|-s(A\cap B_u))}$, independent over $u$. As
$\sum_{u\notin P}|A\cap B_u|=\sum_{i\in A}|E_i\setminus P|\ge k(r-L)$, a tuple violating~\eqref{eq:three} is allowed with
probability less than $q^{-k(r-L)+s(r-k+s)-ak}$. There are at most $2^kq^{(k-s)(r+s)}=2^kq^{kr-s(r-k+s)}$ such tuples
(choose the positions of a basis, those forms, and the rest as combinations). The union over $s$, tuples and $A$ is at
most $\sum_{k\ge1}\binom rk(k+1)2^kq^{-10\ell k}\le\sum_{k\ge1}(4r^{-9})^k\le8r^{-9}$. An event at $v$ depends on at most
$r^2$ columns; a column lies in at most $r$ windows and in at most $r^2$ such events, so each event shares columns with at
most $2r^4$ others. The local lemma applies, and we fix an assignment of the unmarked positions with all window events
and all events~\eqref{eq:three} avoided.

\emph{Step 3: relations are long and few.} Fix a marked $v$ and an allowed family. If $A$ is the support of a minimal
linear relation, then $s(A)=1$, $s$ vanishes on proper subsets, and $k=|A|\ge2$. In~\eqref{eq:three} the sum counts the
unmarked positions lying in all windows of $A$, at most $T_2$ (note $v\in P$). So $r-k+1\le ak+T_2$ and $k\ge d$: every
nonzero relation has weight at least $d$. Next, for $A\subseteq I$ with $|A|=k$,
\begin{equation}\label{eq:four}
\sum_{u\notin P}\binom{|A\cap B_u|}h\le T_h\binom kh,
\end{equation}
since each $h$-subset of $A$ indexes $h$ windows with at most $T_h$ common positions. Let $M$ be the maximum of
$s(A)/\binom{|A|}h$ over $d\le|A|\le T_2$ (or $0$). Then $s(A)\le M\binom{|A|}h$ whenever $|A|\le T_2$, since $s(A)=0$ for
$|A|<d$. If $M>0$, take a maximising $A$ with $|A|=k$ and $s=s(A)$; by~\eqref{eq:three} and~\eqref{eq:four},
$s(r-T_2)\le s(r-k+s)\le ak+MT_h\binom kh=ak+T_hs$, so $M\binom khg\le ak$. As $k/\binom kh$ is non-increasing for $k\ge h$,
$M\le ad/(g\binom dh)$. Finally~\eqref{eq:three} for $A=I$ and~\eqref{eq:four} give
$s(I)^2\le ar+MT_h\binom rh$, and~\eqref{eq:cond} gives $2s(I)<d$.

\emph{Step 4: fill the marks.} Fill the marked positions in any order. At a marked $v$, each window $E_i\ni v$ has at most
$r-1$ assigned vectors, which are independent; choose a nonzero form $n_i$ vanishing on them. This family is allowed,
so by Step~3 and Lemma~\ref{lem:last} some $z$ has $n_i(z)\ne0$ for all $i$; it lies outside every forbidden span, and we
assign it. At the end every window is a basis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
If $T_2+T_h\le(1-\delta)r$ then $g\ge\delta r$ and $d\ge\delta r/(131\ell)$, so $h\le d$ for large $r$. The left side
of~\eqref{eq:cond} is $O(r\log r)+O_{h,\delta}(r(\log r)^{h+1})$, using $T_h\le r$ and $\binom rh/\binom dh=O_{h,\delta}((\log
r)^h)$, while $d^2=\Omega_\delta(r^2/(\log r)^2)$. So Theorem~\ref{thm:random} applies for $r\ge r_0(h,\delta)$.

For the random statement let $r\le m/2$ (otherwise pass to the complement, which is a uniform $(m-r)$-set, by
Lemma~\ref{lem:dual}). We show $T_2\le9r/16$ and $T_3\le5r/16$ with probability $1-e^{-\Omega(r)}$, so $T_2+T_3\le7r/8$
and the first part applies with $h=3$, $\delta=1/8$. List $O$ as a uniformly random sequence $b_1,\dots,b_r$ of distinct
elements. Shifting a common point of $j$ distinct windows to $0$ shows that every such intersection has the form
$\bigcap_{l=1}^{j}(O-b_{i_l})$ for distinct indices $i_l$. Fix $j\in\{2,3\}$, the indices, and condition on their values.
The size $X$ of the intersection counts $y$ with $y+b_{i_l}\in O$ for all $l$. At most $j^2$ values of $y$ send some
$y+b_{i_l}$ to a conditioned value; for each other $y$ the $j$ required points are distinct unconditioned points, all in
$O$ with probability at most $(r/m)^j$. So $\mathbb E[X\mid b_{i_1},\dots,b_{i_j}]\le j^2+r/2^{j-1}$. Expose the
remaining elements one at a time. Replacing one element of $O$ by another changes $X$ by at most $2j$, and coupling
completions by a transposition of two candidate values shows that the martingale differences are bounded by $2j$. By the
Azuma--Hoeffding inequality~\cite{Hoe63,Azu67}, $X$ exceeds its conditional mean by $r/32$ with probability at most
$e^{-r/(8192j^2)}$. For $r\ge32j^2$ this gives $X\le r/2^{j-1}+r/16$ outside that event, and a union bound over at most
$r^j$ index choices finishes the proof, uniformly in $m$.
\end{proof}

\begin{remark}\label{rem:explicit}
The conditions of Theorem~\ref{thm:random} are conservative. Scanning $r=2^e$, with $h=2$ and $T_2=3r/16$ the first
exponent at which~\eqref{eq:cond} and the side conditions hold is $e=53$; with $h=3$, $T_2=9r/16$, $T_3=5r/16$ it is
$e=75$. These are statements about the sufficient condition only.
\end{remark}

\begin{remark}\label{rem:binary}
For $q=2$ Lemma~\ref{lem:last} fails: the equations $n_i(z)=1$ are solvable if and only if every relation among the
$n_i$ has even weight, and one relation of odd weight, however long, blocks the last column.
\end{remark}

\section{Computations}\label{sec:comp}

An exhaustive depth-first search over $\F_q$, filling $w(0),\dots,w(m-1)$ in order, with $w(0)$ fixed (as $GL_r(\F_q)$ acts
transitively on nonzero vectors) and every window checked by Gaussian elimination as soon as it is touched, decided every
offset set up to translation and $x\mapsto-x$. Table~\ref{tab:search} lists the results: every class has a solution.
The row for $m=15$ (ranks $5$, $6$, $7$; $528$ classes) was found by a second program, binary only, that fixes the window
at $0$ to the standard basis (any solution can be moved there by a change of coordinates); the plain search solves the
ranks $5$ and $6$ there as well but is too slow at rank $7$. Each of the $528$ solutions was checked window by window by
a separate script, which also checks that every class is listed once, and a planted error in the second program (only
vectors of weight one allowed) reports all $232$ rank-$7$ classes unsolvable.
The rows with $r=q+1$ are covered by Theorem~\ref{thm:A} and serve as a check; for $q=2$ the rows with $r\ge4$ include
sets outside all of Theorems~\ref{thm:A}--\ref{thm:D}.

\begin{table}[h]
\centering
\begin{tabular}{ccccc}
\toprule
$q$ & $r$ & lengths $m$ & offset classes & without solution\\
\midrule
2 & 3 & $4\le m\le 22$ & 313 & 0\\
2 & 4 & $7\le m\le 16$ & 297 & 0\\
2 & 5 & $8\le m\le 14$ & 231 & 0\\
2 & 6 & $9\le m\le 13$ & 175 & 0\\
2 & 5, 6, 7 & $m=15$ & 111, 185, 232 & 0\\
3 & 4 & $8\le m\le 14$ & 165 & 0\\
\bottomrule
\end{tabular}
\caption{Exhaustive search. Offset classes are counted up to translation and negation; the per-length counts are in the
log file.}
\label{tab:search}
\end{table}

The constructions were also checked by code written independently of the round scripts (see the acknowledgement). For Theorem~\ref{thm:A}, an implementation of the algorithm of Section~\ref{sec:q1} over $\F_2$,
$\F_3$, $\F_5$ completed $4\,259$ random instances with no failure; a second run, in which each eligible greedy choice is the one, among up to $30$
sampled admissible vectors, that leaves the last position fewest options, completed $424$ instances, of which $8$ used the repair
of Case~2, all successfully. On $859$ instances a mutant that fills in random order fails $39$ times, and one that
preassigns a different hyperplane on the second window reaches an invalid state $72$ times. A mutant that chooses $z$ in
Case~2 inside $B$ did not fail, even in the second run, where its changed step is used $8$ times, so that step
rests on the proof alone. For
Theorem~\ref{thm:B}, $192$ lifts over $(q,p)\in\{(2,2),(3,2),(3,3),(5,2),(5,3),(5,5)\}$ gave no failure (with equal
$\alpha$'s, $137$ failed). For Lemma~\ref{lem:arcs}, each of $1\,286$ sets was checked over $\F_2$ and over $\F_3$, all windows each time
($2\,572$ checks), with no failure; on the same sets, labelling with $r$ arcs instead of $r+1$ fails $2\,394$ of these
checks. For Theorem~\ref{thm:C}, $200$ runs with $(q,p)\in\{(2,3),(2,4),(3,3),
(5,3)\}$, half with full fibres, gave no failure ($132$ failures with $c_h=c_0$), and an exhaustive check of all $2\,835$
binary sets of four fibres of two points at $m=21$ and all $10\,206$ at $m=27$ ($59\,535$ and $275\,562$ windows),
run by a round script and again by an independent program, found no failure (with $c_2=c_0$ the independent program
finds $47\,775$ and $221\,130$ failing windows). The count in Lemma~\ref{lem:last} was compared with brute force in $240$ cases, with no mismatch.

\section{Formal verification}\label{sec:lean}

The statements in Table~\ref{tab:lean} are proved in Lean~4 (v4.36.0) with Mathlib, and depend only on the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In Lean, \texttt{Works K O w} says that $w$ is
$K$-linearly independent on every translate of $O$. The independence statements of Theorems~\ref{thm:lift} and~\ref{thm:scalars} are
formalised for an arbitrary homomorphism $\pi$ of abelian groups and any $\tau$ injective on fibres, and specialised to
$\Z_{pn}\to\Z_n$. In Lean these theorems give the linear independence on every translate; the dimension count that makes
the independent family a basis is formalised as \texttt{sum\_card\_levels} for every $\pi$ in Theorem~\ref{thm:lift}
and as \texttt{card\_window} for $\Z_{pn}\to\Z_n$ in Theorem~\ref{thm:scalars}, and the target dimension
($\dim\bigoplus_kV_k$, respectively $h|S|$ over $K$) is not formalised. Lemma~\ref{lem:cover}, and the count of
Lemma~\ref{lem:greedy}, are formalised. The rest of
Theorem~\ref{thm:A} (Lemmas~\ref{lem:watkins} and~\ref{lem:towards} and the case analysis), Lemma~\ref{lem:dual},
the greedy filling step of Lemma~\ref{lem:greedy}, the corollary in Theorem~\ref{thm:B} and the example in
Theorem~\ref{thm:C}, Corollary~\ref{cor:full}, Theorem~\ref{thm:D} and
Theorem~\ref{thm:E} are proved on paper only.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lll}
\toprule
Result & Lean name & File\\
\midrule
Lemma~\ref{lem:greedy}, count & \texttt{WindowCovering.no\_cover} & \texttt{Window/Covering.lean}\\
Lemma~\ref{lem:cover} & \texttt{WindowCovering.pencil\_subspaces} & \texttt{Window/Covering.lean}\\
\quad pencil of hyperplanes & \texttt{pencil\_hyperplanes}, \texttt{pencil\_common} & \texttt{Window/Covering.lean}\\
Theorem~\ref{thm:lift} & \texttt{WindowLifting.lift\_independent} & \texttt{Window/Lifting.lean}\\
\quad Vandermonde step & \texttt{WindowLifting.moments\_zero} & \texttt{Window/Lifting.lean}\\
\quad $\sum_k|S_k|=|O|$ & \texttt{WindowLifting.sum\_card\_levels} & \texttt{Window/Lifting.lean}\\
Theorem~\ref{thm:B}, first part & \texttt{WindowLifting.works\_lift} & \texttt{Window/Lifting.lean}\\
Theorem~\ref{thm:scalars} & \texttt{WindowScalars.window\_independent} & \texttt{Window/Scalars.lean}\\
\quad any $h$ of $c_0,\dots,c_h$ & \texttt{WindowScalars.extend\_linearIndependent} & \texttt{Window/Scalars.lean}\\
Theorem~\ref{thm:C}, first part & \texttt{WindowScalars.works\_restrict} & \texttt{Window/Scalars.lean}\\
\quad $|O|=(p-1)|S|$ & \texttt{WindowScalars.card\_window} & \texttt{Window/Scalars.lean}\\
\bottomrule
\end{tabular}
\caption{Lean names. The files are in the folder \texttt{lean/LeanProofs/} of the release; each name is in the
namespace \texttt{WindowCovering}, \texttt{WindowLifting} or \texttt{WindowScalars} of its file.}
\label{tab:lean}
\end{table}

\section{Data and code}\label{sec:data}

The scripts, logs and Lean files are in the folder \texttt{window-conjecture} of the repository
\url{https://github.com/jvvk/mathematics}. The exhaustive search of Section~\ref{sec:comp} is a C program with a Python
driver and its logs (\texttt{verify/search/}). The round scripts check the constructions of Theorems~\ref{thm:A}--\ref{thm:C} on random and
exhaustive instances; for Theorems~\ref{thm:D} and~\ref{thm:E} they test ingredients only (the gap criterion of
Section~\ref{sec:arcs}, the count of Lemma~\ref{lem:last}, the overlap inequalities, and the explicit bounds of
Remark~\ref{rem:explicit}), not the probabilistic construction itself. The independent checks of Section~\ref{sec:comp} are separate scripts with their mutants.
The Lean files build against Mathlib for Lean v4.36.0.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra), given the conjecture, the source paper and our
earlier notes, found the proofs of Theorems~\ref{thm:A}--\ref{thm:E} in two rounds and wrote the round scripts.
Anthropic's Claude (Opus~5.5) proved the interval case independently (later found to be known~\cite{HT08}), ran the
exhaustive searches, checked every proof line by line with independent code and mutation tests, wrote the Lean
formalisation, searched the literature and wrote the text. In a referee review of the release, Codex found the prior
work on the ingredients credited in the introduction, the error in the proof of Theorem~\ref{thm:C}, and
the solutions at $m=15$, which Claude then reproduced with a second program. The author is responsible for the content.


\begin{thebibliography}{99}
\bibitem{Ali26} M.~Aliabadi, Extremal subspace covers in finite vector spaces, preprint, arXiv:2610.07051v2 (2026).
\bibitem{AS08} N.~Alon and J.~H.~Spencer, \emph{The Probabilistic Method}, 3rd ed., Wiley, Hoboken, NJ, 2008,
doi:10.1002/9780470277331.
\bibitem{Azu67} K.~Azuma, Weighted sums of certain dependent random variables, \emph{T\^ohoku Math. J.} 19(3) (1967),
357--367, doi:10.2748/tmj/1178243286.
\bibitem{BN01} T.~Blackmore and G.~H.~Norton, Matrix-product codes over $\F_q$, \emph{Appl. Algebra Engrg. Comm.
Comput.} 12(6) (2001), 477--500, doi:10.1007/PL00004226.
\bibitem{BJR11} B.~Bollob\'as, S.~Janson and O.~Riordan, On covering by translates of a set, \emph{Random Structures
Algorithms} 38(1--2) (2011), 33--67, doi:10.1002/rsa.20346; arXiv:0910.3815 (lemma numbering as in v2).
\bibitem{BB66} R.~C.~Bose and R.~C.~Burton, A characterization of flat spaces in a finite geometry and the uniqueness of
the Hamming and the MacDonald codes, \emph{J. Combin. Theory} 1(1) (1966), 96--104, doi:10.1016/S0021-9800(66)80007-8.
\bibitem{CE26} Y.~M.~Chee and T.~Etzion, Efficient Baranyai partitions via orbit lifting, preprint,
arXiv:2612.43140 (2026); numbering as in v1.
\bibitem{EL75} P.~Erd\H{o}s and L.~Lov\'asz, Problems and results on 3-chromatic hypergraphs and some related questions,
in \emph{Infinite and Finite Sets} (A.~Hajnal, R.~Rado and V.~T.~S\'os, eds.), Vol.~II, Colloq. Math. Soc. J\'anos
Bolyai 10, North-Holland, Amsterdam, 1975, 609--627.
\bibitem{For66} G.~D.~Forney, Jr., \emph{Concatenated Codes}, MIT Press, Cambridge, MA, 1966.
\bibitem{GHLS20} M.~Gonen, I.~Haviv, M.~Langberg and A.~Sprintson, Minimizing the alphabet size of erasure codes with
restricted decoding sets, in \emph{Proc. IEEE Int. Symp. Inform. Theory (ISIT 2020)}, 2020, 144--149,
doi:10.1109/ISIT44484.2020.9174012; arXiv:2005.06947.
\bibitem{Hoe63} W.~Hoeffding, Probability inequalities for sums of bounded random variables, \emph{J. Amer. Statist.
Assoc.} 58(301) (1963), 13--30, doi:10.1080/01621459.1963.10500830.
\bibitem{HT08} H.~D.~L.~Hollmann and L.~M.~G.~M.~Tolhuizen, Optimal codes for correcting a single (wrap-around) burst of
erasures, \emph{IEEE Trans. Inform. Theory} 54(9) (2008), 4361--4364, doi:10.1109/TIT.2008.928287; arXiv:0712.2182.
\bibitem{KRG17} S.~Kumar, E.~Rosnes and A.~Graell i Amat, Private information retrieval in distributed storage systems
using an arbitrary linear code, in \emph{Proc. IEEE Int. Symp. Inform. Theory (ISIT 2017)}, 2017, 1421--1425,
doi:10.1109/ISIT.2017.8006763; arXiv:1612.07084.
\bibitem{MS77} F.~J.~MacWilliams and N.~J.~A.~Sloane, \emph{The Theory of Error-Correcting Codes}, North-Holland,
Amsterdam, 1977.
\bibitem{MT07} E.~Martinian and M.~Trott, Delay-optimal burst erasure code construction, in \emph{Proc. IEEE Int. Symp.
Inform. Theory (ISIT 2007)}, Nice, 2007, 1006--1010, doi:10.1109/ISIT.2007.4557355.
\bibitem{Wat70} M.~E.~Watkins, Connectivity of transitive graphs, \emph{J. Combin. Theory} 8(1) (1970), 23--29,
doi:10.1016/S0021-9800(70)80005-9.
\end{thebibliography}
\end{document}